\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[T1]{fontenc}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vi}{\operatorname{vein}^{*}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ac}{\operatorname{absconv}}
\newcommand{\off}{\operatorname{off}_{\R}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The fractional vertex index of convex bodies}
\author{Alon Schejter}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The fractional vertex index measures the cost of enclosing a convex body by a metronoid. We determine the sharp asymptotic minimum $2\sqrt{n}(1+o(1))$ for both centered and origin-symmetric bodies. For symmetric bodies equality in our lower bound is characterized by maximal systems of equiangular lines. This gives all minimizers in dimensions 2, 3, 7 and 23. The symmetric maximum is $2n$, attained precisely by cross-polytopes. The ball is stationary under every differentiable variation of its support function, yet nearby symmetric zonoids give both larger and smaller values. This disproves a conjecture of Huang and Slomka in every dimension at least two. Finally, the largest ratio of the ordinary to the fractional index grows linearly with the dimension, and the ball never maximizes it among centered bodies of dimension at least two.
\end{abstract}

\section{Introduction}
How much does it cost to enclose a convex body if each vertex is charged according to its distance from the origin in the gauge of the body? Bezdek and Litvak [6] introduced the vertex index to study this question for symmetric bodies. Their motivation came in part from illumination. At a smooth boundary point of a body strictly enclosed by a polytope, some vertex lies beyond the unique supporting hyperplane and illuminates the point. The gauge also records how far away that vertex lies.

Huang and Slomka [1] replaced the enclosing list by a measure. A vertex of the original list can be modeled by a unit atom. In the fractional problem one may take portions of several atoms, or use a continuous distribution, to form a point of the enclosure. This change makes a difference even for the ball. Its ordinary cost in dimension $n$ is $2n^{3/2}$, while its fractional cost is asymptotic to $\sqrt{2\pi n}$.

Huang and Slomka obtained the upper bound $e^2n$ for centered bodies and a lower bound of order $\sqrt{n}$ under symmetry. They asked in [1, Conjecture 1.6] whether the ball minimizes the index among centered bodies. Our answer is negative even locally. In every dimension $n\ge2$, one can decrease the index by a smooth symmetric perturbation of the ball. A second perturbation increases it.

\subsection{Extremal values}
Write $F(K)=\vi(K)$ and $V(K)=\mathrm{vein}(K)$. Throughout, centered means that the centroid $g(K)$ is zero. Put
\[ m_n=\min_{K=-K} F(K),\qquad a_n=\min_{g(K)=0}F(K),\qquad A_n=\max_{g(K)=0}F(K). \]
All bodies are full dimensional. Both indices are invariant under invertible linear maps. In dimension one both equal two on centered intervals. Define
\[ L_n=\frac{2n(n+1)}{2+(n-1)\sqrt{n+2}},\qquad N=n(n+1)/2. \]

\textbf{Theorem 1.} Every origin-symmetric convex body in $\R^n$ satisfies
\[ L_n\le F(K)\le 2n. \]
Equality on the right holds exactly for linear images of the cross-polytope. Equality on the left holds exactly when, after a linear change of coordinates,
\[ P=\ac\{u_1,\ldots,u_N\}\subseteq K\subseteq Z=\frac{L_n}{2N}\sum_{i=1}^N[-u_i,u_i], \]
where the $u_i$ are unit representatives of $N$ equiangular lines. Here $\ac$ takes the convex hull of the listed points and their negatives. The table gives exact values and outward-rounded intervals. In the rows with inequalities, the configurations give upper bounds only.

\begin{center}
\begin{tabular}{cll}
\toprule
Dimension & Symmetric minimum & Configuration \\
\midrule
$2$ & $m_2=3$ & Regular hexagon \\
$3$ & $m_3=3(\sqrt{5}-1)$ & Icosahedral lines \\
$4$ & $4.27877<m_4<4.32516$ & Eleven lines \\
$5$ & $4.76833<m_5<4.83282$ & Two unbiased frames \\
$6$ & $5.20377<m_6\le 21/4$ & Simplex edge midpoints \\
$7$ & $m_7=28/5$ & 28 equiangular lines \\
$8$ & $5.96620<m_8\le 6$ & Simplex edge midpoints \\
$23$ & $m_{23}=69/7$ & 276 equiangular lines \\
\bottomrule
\end{tabular}
\end{center}

\textbf{Theorem 2.} For $n\ge2$ one has
\[ m_{n-1}\le a_n\le m_n,\quad L_{n-1}<a_n,\qquad 2n\le A_n<n(1+1/n)^n. \]
In particular $a_n$ and $m_n$ are both asymptotic to $2\sqrt{n}$. The classifications in Theorem 1 concern the symmetric class. Section 3.1 extends them to bodies with a group of symmetries whose only common fixed vector is zero.

The proof of the symmetric lower bound uses the first absolute moment of an isotropic measure. Its equality conditions identify the directions that a minimizing measure must use. A construction from finite affine planes then gives the leading constant even when the equality conditions cannot be met. We return to the ball in Section 5 and to the cost of passing from fractional measures to ordinary vertices in Section 6.

\section{Measures and support functions}
For a convex body $K$ with zero in its interior let $p_K$ be its gauge and $h_K$ its support function, so
\[ p_K(x)=\inf\{r>0:x\in rK\},\qquad h_K(y)=\max_{x\in K}\langle x,y\rangle. \]
Write $K^\circ$ for the polar. Following [1,6] put
\[ V(K)=\inf\{\sum_i p_K(v_i):K\subseteq\mathrm{conv}\{v_i\}\},\qquad F(K)=\inf_{K\subseteq M(\mu)}\int p_K\,d\mu. \]
The metronoid $M(\mu)$ consists of all integrals $\int xf(x)\,d\mu(x)$ over measurable $0\le f\le 1$ with $\int f\,d\mu=1$. Here $\mu$ is a positive Borel measure of finite first moment, and the enclosing lists are finite. Taking unit atoms at the vertices gives $F(K)\le V(K)$. For either index, if $K\subseteq L\subseteq aK$ then the values for $K$ and $L$ differ by at most a factor $a$ in either direction, by dilation and gauge comparison. This gives continuity. In the centered case $-K\subseteq nK$, so normalizing the symmetric core by John's theorem gives compactness up to linear maps. Thus both indices and their ratio attain their extrema on both classes.

To check this asymmetry bound, let a linear functional range over $[a,b]$ on $K$. A uniform point has value at least $a+s(b-a)$ with probability at least $(1-s)^n$ for $0\le s\le1$, by taking a homothetic copy about a maximizer. Integration gives $0\ge a+(b-a)/(n+1)$, so $b\le -na$.

\textbf{Lemma 1.} The value $F=F(K)$ is the least constant admitting a random vector $X$ in $K$ such that for every $y$,
\[ h_K(y)\le F\,\E\langle X,y\rangle_+,\qquad t_+=\max(t,0). \]
Indeed, for an admissible measure of cost $T$, push $p_K(x)d\mu(x)/T$ forward by $x\mapsto x/p_K(x)$ away from zero. The support of the metronoid in direction $y$ is at most $\int\langle x,y\rangle_+\,d\mu(x)$, proving necessity at cost $T$. Conversely, the law of $FX$ plus a unit atom at zero gives precisely the support function on the right, by selecting the positive half-space and filling the unused mass at zero. Its cost is at most $F$. Compactness of laws on $K$ gives attainment.

For $K=-K$, averaging the optimal law with its reflection gives the equivalent inequality
\[ h_K(y)\le c\,\E|\langle X,y\rangle|,\qquad c=F(K)/2. \]
Conversely, if this inequality holds for some $c$, introducing an independent uniform sign gives $F(K)\le 2c$. Write $Z(X)$ for the symmetric zonoid with support $\E|\langle X,y\rangle|$. It consists of integrals $\E[fX]$ with $|f|\le1$, by weak star compactness and evaluation of its support. The inequality thus means $K\subseteq cZ(X)$. Applying a surjective linear map to a body and its law shows that neither index increases under such maps, using the image of the enclosing list for $V$.

\subsection{Duality and the maximum}
Normalize $y$ by $h_K(y)=1$. The reciprocal of the least cost in Lemma 1 is the value of the game with payoff $\langle x,y\rangle_+$, maximized over laws on $K$ and minimized over laws on the polar boundary. Both sets of laws are compact and convex and the integrated payoff is continuous and bilinear. The minimax theorem, followed by approximation by finite laws, gives
\[ F(K)=\sup_{(y_i)}\frac{\sum_i h_K(y_i)}{\max_{x\in K}\sum_i\langle x,y_i\rangle_+}=\sup_{(y_i)}\frac{\sum_i h_K(y_i)}{\max_I h_K(\sum_{i\in I} y_i)}. \]
Here the lists are finite and not identically zero. Positive homogeneity absorbs their weights. Finite approximation is uniform in $x$ by compactness. The last equality selects the positive summands.

For symmetric $K$, averaging $x$ and $-x$ and then doubling a list by reflection gives
\[ F(K)=2\sup_{(y_i)}\frac{\sum_i h_K(y_i)}{\max_{x\in K}\sum_i|\langle x,y_i\rangle|}=2\pi_1(I_E),\qquad E=(\R^n,h_K). \]
The last expression uses the absolutely summing norm of the identity. Equivalently $1/F(K)$ is the Macphail constant of $E$ [7,8]. Thus the symmetric maximum is also the classical characterization of $\ell_\infty^n$ by this norm [9,10]. We give a geometric proof to see how the contact points determine equality.

\textbf{Proof of the upper bound in Theorem 1.} In the position of the minimum-volume enclosing ellipsoid, $K\subseteq B_2^n$ and the contact decomposition gives $\sum c_i u_i u_i^T=I$ with $c_i>0$, $|u_i|=1$, $u_i\in K$. Combine parallel lines. For $|y|=1$,
\[ h_K(y)\le1=\sum_i c_i\langle u_i,y\rangle^2\le\sum_i c_i|\langle u_i,y\rangle|. \]
The weights sum to $n$, giving $F(K)\le2n$. Equality of the two ends is possible only along contact lines orthogonal to every other contact line. If there are none, compactness permits scaling down. If there are between one and $n-1$, transfer a small positive amount of weight from another line to these lines. This strictly improves the inequality on the old equality set. It improves it on a neighborhood by continuity of the change, and sufficiently small transfers preserve strictness on the compact complement. Scaling down again proves strict inequality.

\subsection{Cross-polytopes, simplices and cubes}
It remains to consider $n$ orthogonal contact lines. They form a basis, with weights one. Rotate to the coordinate axes. If $K$ contains any $x$ outside $B_1^n$, put
\[ d_i=|x_i|-(\sum_j|x_j|-1)/n. \]
Replace the axis weights by $1-\epsilon d_i$ and add weight $\epsilon$ at $x$. The total weight remains $n$ and each weight is positive for small $\epsilon>0$. The increase at each old equality direction $\pm e_i$ is $\epsilon(\sum_j|x_j|-1)/n>0$. The same compactness argument proves strictness. Thus equality requires $K=B_1^n$. Conversely summing the symmetric inequalities of Lemma 1 at $e_i$ gives $n\le(F/2)\E\|X\|_1\le F/2$. This finishes the maximum assertion.

\textbf{The contrast with ordinary enclosures.} The cross-polytope encloses itself with ordinary cost $2n$. The inequalities just proved force both indices to equal $2n$. Its ordinary cost is small because it has few vertices. For the fractional cost, each coordinate direction requires its own share of the total mass, since a point of the cross-polytope has only one unit of total absolute coordinate sum. This is why a body with an inexpensive ordinary enclosure can maximize the fractional index.

\textbf{Simplices.} Every simplex $K$ with zero in its interior satisfies $F(K)=V(K)=n+1$. For each vertex $v_i$ choose a functional $y_i$ which is one there and constant on the opposite facet. That constant is negative since zero is interior. Thus $\sum_i\langle x,y_i\rangle_+\le1$ by convexity and evaluation at the vertices. The dual formula gives the lower bound and the simplex itself gives the upper bound.

\textbf{Cubes.} For independent uniform signs $\varepsilon_i$ let $S=\sum_i\varepsilon_i$. Then
\[ F(B_\infty^n)=2n/\E|S|. \]
Indeed, for any $x$ in the cube, $\E|\sum_i\varepsilon_i x_i|\le\E|S|$ by convexity at the vertices. Average Lemma 1 over sign directions to get the lower bound. For the reverse bound take $X$ uniform on the vertices. On $\sum|y_i|=1$, sign symmetry and convexity under permutation averaging minimize $\E|\langle X,y\rangle|$ at the constant vector with entries $1/n$.

\section{Minimizers and equiangular lines}
A family of lines is equiangular if the absolute inner product of unit representatives is constant over distinct pairs. The upper bound $N=n(n+1)/2$ follows by considering the rank-one matrices $u_i u_i^T$. Their Gram matrix for the trace inner product has diagonal one and a common off-diagonal entry strictly less than one, so they are linearly independent. We call systems attaining this limit maximal.

\textbf{Proof of the lower bound.} Let $c=F(K)/2$ and choose an optimal law $X$ from Lemma 1. Its support spans the space by the support inequality. Apply a common linear change to $K$ and $X$ so that $\E XX^T=I/n$. For an independent copy $X'$ the isotropic moment inequality of Bukh and Cox [2, Lemma 5] gives
\[ 1=\E|X|^2\le \E h_K(X)\le c\,\E|\langle X,X'\rangle|\le c\,\frac{2}{L_n}. \]
Equality forces the law to give mass $1/N$ to each antipodal pair of a maximal equiangular system, supported on its unit representatives and their negatives. This yields both inclusions of Theorem 1.

Conversely, such lines form a tight frame with common absolute inner product $s=1/\sqrt{n+2}$ off the diagonal [2]. Thus
\[ \sum_j\sgn\langle u_i,u_j\rangle u_j=(1+(N-1)s)u_i=\frac{2N}{L_n}u_i. \]
Indeed, use $\sum_j u_j u_j^T=(N/n)I$ on the off-diagonal terms. Hence the inclusions are consistent, and the uniform law on the representatives proves sufficiency. Systems exist for $n=2,3,7,23$ [2]. In the plane the outer zonotope is the inner regular hexagon. In higher equality dimensions the inclusion is strict [3, Lemma 3.2].

Write the Gram matrix as $I+sS$ for an integral matrix $S$ with zero diagonal. For $n>3$ equality requires $n+2$ to be a perfect square. The eigenvalue $-1/s$ of $S$ has multiplicity $N-n>N/2$. If irrational, its conjugate has the same multiplicity, an impossibility.

\textbf{Which bodies minimize?} In the plane the only minimizers are affine-regular hexagons centered at zero. In dimension three the inner body is a regular icosahedron in suitable coordinates, and the outer one is the sum of six scaled segments along its vertex lines. To check uniqueness of the line system, orient the representatives so that the first row of $S$ is positive off the diagonal. Tightness gives $S^2=5I$. Thus among the other five indices each has exactly two positive neighbors, forming a five-cycle. This determines the Gram matrix up to relabeling, and the six axes through opposite vertices of a regular icosahedron realize it. All symmetric bodies between them minimize. The same description with 28 or 276 lines applies in dimensions seven and twenty-three.

This is precisely the pair of inclusions in the characterization by Kobos [3, Theorem 1.2] of dual unit balls of spaces with maximal absolute projection constant in these dimensions. By [3, Corollary 5.2 and its proof] there are continuum many linearly inequivalent minimizers in each of the three higher dimensions. The lower-bound argument above uses the moment inequality directly and makes no uniqueness assumption on the lines.

\subsection{Removing the symmetry assumption}
Let $S(K)=\mathrm{conv}(K\cup(-K))$. Given any optimal law $X$ in Lemma 1, project onto a hyperplane perpendicular to $\E X$, using any hyperplane if the mean is zero. Denote the projection by $P$. On that hyperplane the signed mean term vanishes and testing both signs gives
\[ h_{S(PK)}(y)\le (F(K)/2)\E|\langle PX,y\rangle|. \]
Consequently $F(K)\ge F(S(PK))\ge m_{n-1}$. This proves the lower estimate in Theorem 2 even without centering. If $\E X=0$, the same argument in the full space gives $F(K)\ge F(S(K))$.

\textbf{Theorem 3.} Suppose a compact group of linear symmetries of $K$ has zero as its only common fixed vector. Then
\[ F(K)=F(S(K)). \]
Indeed, averaging an optimal law on $K$ over the group preserves feasibility and gives mean zero, proving one inequality. Conversely take an optimal law on $S(K)$ in the absolute-value formulation. Approximate it by finite laws. For each atom decompose its location into a convex combination of points of $K\cup(-K)$, split the mass accordingly and reflect negative representatives into $K$. By convexity this can only increase each absolute moment. Taking a weak limit gives a law on $K$ satisfying the same absolute inequalities for $S(K)$. Average over the group with its Haar probability. Its mean is now zero, so Lemma 1 gives the reverse bound.

\textbf{Equality.} Within this class the minimum is $m_n$, and in the equality dimensions one tests the inclusions of Theorem 1 on $S(K)$. The maximum is still $2n$ and only cross-polytopes attain it. To see the last assertion, suppose $S(K)$ is a cross-polytope. Each opposite pair of vertices has a representative in $K$. Its orbit lies among the signed basis vectors and has mean zero, so also contains its negative. Hence $K=S(K)$.

In particular, among planar bodies invariant under rotation by $2\pi/3$ about zero, the minimum is three. Equality holds precisely when the body lies between an equilateral triangle centered at zero and the regular hexagon obtained by adjoining its negative. Indeed the symmetric hull must be an affine-regular hexagon. Rotation acts on its vertices by two cyclic steps in one direction or the other, so it is regular and one complete alternate triple lies in $K$.

\subsection{Strictness after projection}
We prove the refinement $F(K)>L_{n-1}$ for every body with zero in its interior. It suffices to rule out equality in the projection argument. Write $d=n-1$, $N=d(d+1)/2$ in this proof, and suppose $F=F(K)=L_d$. Write $X=(Y,H)$ using the projection just constructed, so $\E Y=0$. The convex hull of the support of $X$ contains zero in its interior. Otherwise a separating functional would contradict Lemma 1.

Normalize the projected law as in Section 3. Equality forces $Y$ to lie on the unit representatives $\pm u_i$ of a maximal equiangular system in dimension $d$, with
\[ \Pr(Y=\pm u_i)=(1\pm a_i)/(2N),\qquad Ua=0,\qquad U=(u_1,\ldots,u_N). \]
For $d=1$ this follows directly from equality in $\E|Y|\le\sqrt{\E Y^2}=1$. Put $S_{ij}=\sgn\langle u_i,u_j\rangle$. If $(\sigma u_i,h)$ belongs to the support, test Lemma 1 at $(\sigma u_i,\epsilon)$ for both signs of small $\epsilon$. The left side dominates $1+\epsilon h$, while the right side is affine near zero and equals one at zero. Indeed all scalar products are nonzero, $H$ is bounded, and the mean of $Y$ is zero. Equating slopes gives
\[ h=\kappa+\sigma z_i,\qquad\kappa=F\,\E H/2,\qquad z_i=(F/2)\E[H\,\sgn\langle u_i,Y\rangle]. \]
Substitution yields $\beta z=S(z+\kappa a)$ with $\beta=2N/F$. The Gram matrix is $U^TU=(1-s)I+sS$, $s=1/\sqrt{d+2}$. Tightness gives eigenvalue $\beta$ for $S$ on the range of $U^T$, and $\lambda=1-1/s<0$ on the kernel of $U$. These formulas also hold for $d=1$, with trivial kernel.

Subtract a linear functional of $Y$ from $H$ to remove the component of $z$ in the range of $U^T$. This shear leaves $\kappa$ unchanged. The remaining component is $\kappa\lambda a/(\beta-\lambda)$. Hence every transformed height is
\[ \kappa(1+\sigma\lambda a_i/(\beta-\lambda)). \]
Since $|a_i|\le1$, all heights have one strict sign or all vanish. This contradicts the interior condition. Compactness now gives $a_n>L_{n-1}$.

\subsection{An upper bound under centering}
Suppose $g(K)=0$. Let $U$ be uniform in $K$ and $X=U/p_K(U)$ its radial projection to the boundary. The radius $p_K(U)$ is independent of $X$ and has distribution function $s^n$ on $[0,1]$, by scaling. For $h_K(y)=1$ choose $v\in K$ with $\langle v,y\rangle=1$. Integration of the linear functional over the copy $K_t=(1-t)K+tv$ gives
\[ \frac{n}{n+1}\E\langle X,y\rangle_+=\E\langle U,y\rangle_+\ge t(1-t)^n. \]
Indeed the copy has relative volume $(1-t)^n$ and centroid $tv$. At $t=1/(n+1)$, Lemma 1 yields $F(K)\le n(1+1/n)^n$.

\textbf{Why the inequality is strict.} Suppose equality holds for $n\ge2$. The law of $X$ is then optimal in the game of Section 2.1. Take an optimal opposing law on the polar boundary. The average payoff against it is at most $1/F(K)$ at each $x\in K$ and equals this value almost surely under $X$. Since the radial law has full support on the boundary, continuity gives equality everywhere on the boundary. Thus the opposing law spans the space, since otherwise a boundary point perpendicular to its span would have payoff zero.

Each direction in its support must attain equality in the preceding integral estimate, by continuity and optimality. Hence the positive cap $K\cap\{x:\langle x,y\rangle\ge0\}$ equals $K_t$. Indeed the symmetric difference has zero volume off the cutting plane, and both closed convex bodies have interior. Their minimum height is zero, so the minimum on $K$ is $-1/n$. Its minimizing face $D$ maps onto the entire central section. Thus $D$ is a facet.

The pyramid $\mathrm{conv}(D\cup\{v\})$ lies in $K$ and has exactly this central section. A point of $K$ at negative height outside the pyramid would give a new section point by joining it to $v$. For a point at positive height below one, join it to all of $D$. At height zero this gives a translated scaled copy of $D$ inside the section. Testing its support in each horizontal direction forces the point into the corresponding pyramid slice. More explicitly, identify slices with subsets of the horizontal space and write $v'$ and $x'$ for horizontal components. If $x$ has height $h>0$ and the base has height $-b$, then
\[ \frac{hD+bx'}{h+b}\subseteq\frac{D+bv'}{1+b},\qquad x'\in\frac{1-h}{1+b}D+\frac{h+b}{1+b}v'. \]
The second relation follows by taking support functions in the first, and includes $h=1$. Hence $K$ is that pyramid.

Choose $n$ independent such normals. Their apices are distinct since all other extreme points determine the base of a pyramid. All remaining extreme points belong to the intersection of the $n$ base hyperplanes, hence number at most one. Thus $K$ is a simplex, contradicting $F(K)=n+1<n(1+1/n)^n$. Compactness gives the strict bound for $A_n$.

\section{The asymptotic minimum}
Recall that $\E[fX]\in Z(X)$ whenever $|f|\le1$. We build symmetric bodies in dimensions close to any prescribed dimension and then project.

\textbf{An affine plane construction.} Let $q$ be prime and index the $q^2$ coordinates by the points of the affine plane over the field with $q$ elements. Choose one of its $q(q+1)$ lines uniformly. On the chosen line assign independent uniform signs, and put zero elsewhere. Let $X$ be the resulting vector and let $K$ be the convex hull of all possible outcomes. This body is symmetric and full dimensional, since flipping a single sign gives each coordinate direction.

Fix an outcome $v$ supported on a line $L$. If the random line meets $L$ in exactly one point $p$, take $f=v_pX_p$. Otherwise take $f=0$. Conditional on any such line, the expected value of $fX$ is $v_p e_p$. Exactly $q$ lines other than $L$ pass through each of its points. Therefore
\[ \E[fX]=\frac{v}{q+1},\qquad K\subseteq(q+1)Z(X). \]
The representation in Section 2 is preserved by any surjective linear map applied to both $K$ and $X$. It follows that
\[ m_n\le 2(q+1)\qquad (n\le q^2). \]
Taking the least prime $q\ge\sqrt{n}$ and using the prime number theorem proves the asymptotic assertion of Theorem 2 together with Section 3.1. In particular, $m_n/F(B_2^n)$ (see Section 5) tends to $\sqrt{2/\pi}$.

\textbf{A sharper subsequence.} When $n$ is a power of four there exist $r=n/2+1$ real mutually unbiased orthonormal bases [2, Definition 19 and subsequent discussion]. Two vectors from distinct bases have absolute inner product $1/\sqrt{n}$. Choose $X$ uniformly among all $rn$ vectors and take $K$ to be their absolute convex hull. For each listed vector $v$, the signed sum over its own basis gives $v$ and the sum over each other basis gives $\sqrt{n}v$, with the sign of a zero inner product taken to be zero. Consequently
\[ m_n\le \frac{2rn}{1+(r-1)\sqrt{n}}=2\sqrt{n}+\frac{4}{\sqrt{n}}+O(1/n). \]
Since $L_n=2\sqrt{n}+2/\sqrt{n}+O(1/n)$, the difference $m_n-2\sqrt{n}$ has order $1/\sqrt{n}$ along these dimensions. The two estimates leave the coefficient undetermined.

\textbf{Passing to a higher dimension.} Write $M=m_n/2$. For integers $1\le k\le M+1$,
\[ m_{n+k}/2\le M+k/(M+1). \]
Take an optimal $X$ in Section 2. Put $b=M/(M+1)$, give the law of $X$ mass $M-kb$ and each law of $bX+\varepsilon e_i$ mass one, where the $e_i$ are the new coordinate vectors and $\varepsilon$ is an independent uniform sign. The sum of the corresponding weighted zonoids contains $MZ(X)$ by averaging over the signs. It also contains each $bMZ(X)+[-e_i,e_i]$, since the $i$th summand supplies the segment and the others supply $(M-b)Z(X)$. Thus it contains the absolute convex hull of all the supports. Normalize the combined law and apply Section 2 to that hull.

\subsection{An eleven-line example in dimension four}
\textbf{A criterion for exact evaluation.} Suppose unit vectors $v_i$ span the space and positive weights $w_i$ satisfy
\[ v_i=\sum_j w_j\,\sgn\langle v_i,v_j\rangle v_j\qquad\hbox{for every }i. \]
For $P=\ac\{v_i\}$ and $Z=\sum_i w_i[-v_i,v_i]$ one then has
\[ P\subseteq Z,\qquad F(P)=2\sum_i w_i. \]
Indeed, the inclusion gives the upper bound by Section 2. Also $h_Z(v_i)=1$, so convexity gives $h_Z\le 1$ on $P$. If $X$ takes values in $P$ and satisfies the symmetric inequality of Lemma 1 with constant $c$, then
\[ \sum_i w_i=\sum_i w_i h_P(v_i)\le c\,\E h_Z(X)\le c. \]

\textbf{The construction.} Motivated by the eleven-vector problem discussed in [4], give two vectors weight $a$ each, eight vectors weight $b$ each and a last vector weight $c$, where
\[ b=\frac{\sqrt{2}-1}{2},\qquad a=\frac{1-2b}{2+12b},\qquad c=\frac{1}{1+2a+8b/(1-2b)}. \]
Put $r=\sqrt{1-c^2}$, $u=2ar/(1-2b)$, $z=c/(1-2b)$ and $l=\sqrt{1-u^2-z^2}$. Use the following unit vectors, with $\theta_j=\pi j/4$ for $0\le j\le 7$,
\[ v_{\pm}=(0,0,r,\pm c),\qquad v_j=(l\cos\theta_j,l\sin\theta_j,u,(-1)^j z),\qquad v_*=(0,0,0,1). \]
They span $\R^4$. Within the first pair all signs are positive, as are all signs between this pair and the eight vectors. The signs against $v_*$ are respectively $\pm 1$ and $(-1)^j$. Within the octagon the signs are positive at cyclic distances zero, one and two, and negative at distances three and four. To check this, use $l^2\cos(\pi k/4)+u^2+(-1)^k z^2$ at distance $k$. The enclosures $0.244<c<0.245$, $0.432<u<0.433$, $0.417<z<0.418$ follow by substitution.

The cyclic sign matrix acts by $2$ on the constant and alternating vectors, and by $2+2\sqrt{2}$ on the sine and cosine vectors. Thus the criterion reduces to
\[ 2ar+8bu=r,\qquad 2ar+2bu=u,\qquad (2+2\sqrt{2})b=1, \]
\[ 2bz+c=z,\qquad 2ac+8bz+c=1. \]
These identities follow directly from the definitions. Hence
\[ m_4\le F(P)=2(2a+8b+c)=\frac{1076\sqrt{2}-1007}{119}. \]

\subsection{Three more explicit examples}
\textbf{Dimension five.} In the hyperplane perpendicular to the all-ones vector in $\R^6$, take the two frames studied in [5]. The first is obtained by normalizing the six vectors $e_i-\mathbf{1}/6$. For the second choose one representative of each antipodal pair of balanced sign vectors divided by $\sqrt{6}$. This gives ten further unit vectors.

The absolute inner products within the two families, off the diagonal, are respectively $1/5$ and $1/3$. Between families the absolute inner product is $1/\sqrt{5}$. The average outer product in each family is $I/5$ on the hyperplane, by permutation symmetry and trace.

Let $v$ be any listed vector. The average of $\sgn\langle v,x\rangle x$ over its own family is a multiple of $v$, by separating the diagonal term and using the common absolute inner product on the remaining terms. The multiplier is $1/3$ for the first family and $2/5$ for the second. Averaging over the other family gives $v/\sqrt{5}$ by tightness.

Give total weights $A=3\sqrt{5}-6$ and $B=3\sqrt{5}-5$ to the two families, uniformly within each. Since
\[ A/3+B/\sqrt{5}=A/\sqrt{5}+2B/5=1, \]
the criterion of Section 4.1 gives
\[ m_5\le F(P)=2(A+B)=12\sqrt{5}-22. \]

\textbf{Simplex edges.} For $n\ge 4$ take all normalized edge midpoints of a regular simplex centered at zero, as in [4]. Equivalently, normalize
\[ e_i+e_j-\frac{2}{n+1}\mathbf{1},\qquad 1\le i<j\le n+1, \]
in the hyperplane perpendicular to $\mathbf{1}$. These vectors span it by taking differences. For a fixed edge, the signed sum over all vectors is parallel to the corresponding vector by invariance under the permutations preserving that edge. Its multiplier equals the sum of absolute inner products. There are $2(n-1)$ adjacent edges and $(n-1)(n-2)/2$ disjoint edges. The sum is
\[ 1+2(n-1)\frac{n-3}{2(n-1)}+\frac{(n-1)(n-2)}{2}\frac{2}{n-1}=2(n-2). \]
Giving every vector weight $1/(2(n-2))$ proves
\[ m_n\le F(P)=\frac{n(n+1)}{2(n-2)},\qquad m_6\le 21/4,\qquad m_8\le 6. \]

\subsection{An equivalent matrix problem}
The matrix parameter in [2, Definition 9] gives another formulation of the remaining minimum problem. Let $\off(d,n)$ be the infimum of the largest absolute off-diagonal entry of a real $(d+n)$ by $(d+n)$ matrix of rank at most $d$ with diagonal entries one. The matrix need not be symmetric. Using rank exactly $d$ gives the same infimum, since one can approximate any lower-rank matrix by rank-$d$ matrices and then rescale the rows to restore the diagonal.

\textbf{Proposition.} For every fixed $n$,
\[ m_n=2\lim_{d\to\infty}d\,\off(d,n). \]
To see this, set $N=d+n$. For any such matrix $A$ with largest off-diagonal magnitude $\delta$, take $n$ independent vectors in its kernel as columns of a matrix $V$. Its rows $v_i$ span $\R^n$. Since $V=(I-A/(1+\delta))V$, each row is a combination of all rows with coefficients bounded in modulus by $\delta/(1+\delta)$. The uniform law on the rows therefore shows that
\[ m_n/2\le N\delta/(1+\delta). \]

Conversely, take a minimizing body and law in Section 2 with $c=m_n/2$. Approximate the law by uniform measures on $N$ points $v_i$ of the body, allowing repetitions. This can be done for all sufficiently large $N$ by approximating a finite partition's weights by multiples of $1/N$ and taking partitions of decreasing mesh. The integrals of $|\langle y,x\rangle|$ converge uniformly over unit $y$ by equicontinuity. Since $h_K$ is bounded away from zero there, for any $\varepsilon>0$ and every sufficiently large $N$,
\[ K\subseteq\frac{c+\varepsilon}{N}\sum_i[-v_i,v_i]. \]
Thus the matrix $V$ of these rows has rank $n$ and $V=CV$ with every entry of $C$ bounded in modulus by $(c+\varepsilon)/N$. Normalize the rows of $I-C$ to diagonal one. This gives $\off(d,n)\le(c+\varepsilon)/(N-c-\varepsilon)$ and proves the limit. Requiring a positive semidefinite Gram matrix would be an additional restriction.

\textbf{A second formulation.} For any bounded random vector $X$ with spanning support define $P_X=\ac(\mathrm{supp}(X))$, taking the closed hull. Lemma 1 implies
\[ m_n/2=\inf_X\max_{|y|=1}\frac{h_{P_X}(y)}{\E|\langle X,y\rangle|}. \]
Indeed each displayed maximum bounds $m_n/2$ from above by taking $K=P_X$, and an optimal law of a minimizing body gives the converse. In particular every optimal law, when paired with a minimizing body, gives a minimizer by taking its absolute convex hull.

The matrix formulation emphasizes the difference between exhibiting a configuration and proving its optimality. For instance the eleven-line construction in Section 4.1 bounds the limit for $n=4$ from above. To prove it optimal one would need a matching bound for arbitrary rank-constrained matrices, including those without symmetry.

\section{The ball and the cosine transform}
Write $B=B_2^n$ and use uniform spherical probability $\sigma$. Averaging Lemma 1 over $y$ on the sphere, and taking $X$ uniform for the reverse bound, gives
\[ F(B)=2/\beta,\qquad\beta=\int |y_1|\,d\sigma(y)=\frac{\Gamma(n/2)}{\sqrt{\pi}\,\Gamma((n+1)/2)}. \]
In particular $F(B)\sim\sqrt{2\pi n}$, as in [1]. Theorem 2 now gives
\[ \lim_{n\to\infty}m_n/F(B_2^n)=\lim_{n\to\infty}a_n/F(B_2^n)=\sqrt{2/\pi}. \]

\textbf{Spherical measures.} Use the normalized cosine transform
\[ Tg(u)=\frac{1}{\beta}\int|\langle u,x\rangle|g(x)\,d\sigma(x). \]
It has multiplier one on constants and nonzero multipliers on all even harmonics. Indeed, on degree $2k$ for $k\ge1$ the multiplier is $(-1)^{k-1}(2k-3)!!/((n+1)(n+3)\cdots(n+2k-1))$ by the Funk-Hecke formula, with $(-1)!!=1$. Thus every even polynomial on the sphere has a polynomial inverse with the same integral, and the transform is injective on even measures by density.

In Section 2 one can transfer the cost to a measure $D$ on the unit sphere. In units of $F(B)$ the cost is $\int p_K(u)\,dD(u)$ and feasibility means
\[ SD(y):=\frac{1}{\beta}\int (|\langle u,y\rangle|+\langle u,y\rangle)\,dD(u)\ge h_K(y). \]
Indeed, transfer mass at $x$ to $x/|x|$ with multiplier $\beta |x|/2$. Conversely for $M=D(S^{n-1})>0$ use the law $D/M$ at radius $2M/\beta$ plus a unit atom at zero.

\textbf{Two-sided estimates.} Write $S$ and $T$ also for their action on densities with respect to $\sigma$. On even measures the two operators coincide. The kernel of $S$ is symmetric in its two arguments. Therefore for positive measures $D,N$ with $SD\ge h_K$ and $SN\le p_K$ one has
\[ \int h_K\,dN\le F(K)/F(B)\le\int p_K\,dD. \]
Indeed $\int h_K\,dN\le\int SD\,dN=\int SN\,dD\le\int p_K\,dD$ for every feasible $D$, by Tonelli's theorem for the nonnegative kernel. Now take the infimum over $D$.

In particular, if $K$ and $K^\circ$ are origin-symmetric zonoids, both inequalities can be made equalities. Use their even generating measures, scaled to satisfy $TD=h_K$ and $TN=h_{K^\circ}=p_K$. Interchanging them proves $F(K)=F(K^\circ)$ in this class. This includes every symmetric planar body, since every centrally symmetric polygon is a sum of segments up to translation, and polygons approximate planar bodies.

\subsection{Consequences of the representation}
\textbf{Length in the plane.} Write $\mathrm{per}_K(K)$ for the length of the entire boundary of a symmetric planar body in its own norm. One obtains the classical planar relation with the Macphail constant [16] in the form
\[ F(K)=\mathrm{per}_K(K)/2. \]
Indeed, a symmetric polygon is the sum of the segments $[-v_i,v_i]$, where $2v_i$ runs through one edge vector from each opposite pair. The sum has precisely the prescribed ordered edge vectors and center. Its generating measure in Section 5 assigns total mass $\beta |v_i|$ to the pair of directions of $v_i$. Its polar is also a zonoid, so equality in the two-sided estimate gives
\[ F(K)=2\sum_i p_K(v_i)=\mathrm{per}_K(K)/2. \]
For the limit choose symmetric inscribed polygons whose vertices become dense and whose lengths in the fixed norm tend to the boundary length, by refining partitions. Uniform convergence of their gauges on the unit sphere gives the same limit in their own norms. Section 2 then proves the assertion.

\textbf{Direct sums.} For bodies $K$ and $L$ in complementary coordinate spaces with zero in their interiors put
\[ Q=\mathrm{conv}((K\times\{0\})\cup(\{0\}\times L)). \]
Then $F(Q)=F(K)+F(L)$ even in the absence of symmetry. For the upper bound mix the laws in Lemma 1 with probabilities proportional to the two costs. The resulting support bound dominates $h_K(y)+h_L(z)$, hence also the maximum $h_Q(y,z)$. For the reverse inequality normalize lists in Section 2.1 to have denominator one and concatenate them in the two coordinate spaces. The combined denominator is one, by convexity and evaluation on the two embedded bodies. The numerators add, proving the claim by approximation.

\textbf{Polytopes.} For a polytope it suffices to put the law of Lemma 1 on its vertices. Splitting any point into a convex combination of vertices increases every positive-part average by convexity. Equivalently, use finite approximations and compactness as in Section 3.1. All directional constraints reduce to finitely many linear inequalities by subdividing the normal fan according to the signs of the scalar products with the vertices and testing each resulting cone on its extreme rays.

\subsection{The first variation at the ball}
\textbf{Theorem 4.} Suppose $h_{K_t}=1+tf+o(t)$ uniformly on the sphere for a continuous real function $f$. Then $F(K_t)/F(B)=1+o(t)$, without any symmetry assumption.

\textbf{Proof.} First take $f$ polynomial with remainder $O(t^2)$. Write $f=e+w$ on the sphere, with $e$ even and $w$ odd. All remainders for support functions are uniform. Write $h_t=h_{K_t}$. The gauge on the sphere satisfies
\[ p_{K_t}(u)=1-tf(u)+O(t^2). \]
Indeed the gauge is the maximum of $\langle u,v\rangle/h_t(v)$ over unit $v$. For the smooth model $1+tf$, the maximum at $t=0$ has tangent Hessian $-I$, so the maximizer moves by $O(t)$ uniformly. A uniform $O(t^2)$ change to the support changes the maximum by $O(t^2)$. It suffices to take $t>0$, replacing $f$ by $-f$ for the other side.

Choose $a$ minimizing $\int|w(u)-\langle a,u\rangle|\,d\sigma(u)$, a coercive continuous function of $a$. Put $b(u)=\mathrm{sign}(w(u)-\langle a,u\rangle)$ with sign zero at zero. Then
\[ \int u b(u)\,d\sigma(u)=0,\qquad \int wb\,d\sigma=\int|w(u)-\langle a,u\rangle|\,d\sigma(u). \]
If the residual polynomial vanishes identically, both equalities are immediate. Otherwise its zero set has measure zero and the first equality follows by differentiation at the minimum. The second follows from the first.

For $\delta>0$ choose an even polynomial $q$ exceeding $e(u)+|w(u)-\langle a,u\rangle|$ by between $\delta/3$ and $\delta$, using uniform approximation. Take $Tg=q$ with $g$ an even polynomial. For $C>\max|g|+n\beta|a|$ use the densities
\[ D_{\pm}(u)=1+(1-Ct)b(u)\pm t(g(u)+n\beta\langle a,u\rangle). \]
Both are nonnegative for sufficiently small $t>0$. Since $\int ub\,d\sigma=0$ and $\int uu^T d\sigma=I/n$, their one-sided transforms are
\[ SD_{\pm}(y)=1\pm t(q(y)+\langle a,y\rangle). \]
Our choice of $q$ gives $SD_+\ge h_{K_t}$ and $SD_-\le p_{K_t}$ for small $t$. Section 5 bounds the relative cost from above by $\int p_{K_t}D_+\,d\sigma$ and from below by $\int h_{K_t}D_-\,d\sigma$. These expand respectively as
\[ 1\pm t\int(q-e-wb)\,d\sigma+O(t^2). \]
The integral is between zero and $\delta$. Let $t$ tend to zero and then $\delta$ to zero.

For continuous $f$ choose a polynomial $P$ with uniform error at most $\delta$. For small $t$ the function $1+tP$ is a support function since its spherical Hessian plus its value times the identity is positive definite. Its error from $h_{K_t}$ is at most $\delta |t|+o(|t|)$. Both supports exceed $1/2$, so the bodies are contained in one another up to a factor $1+2\delta |t|+o(|t|)$. Applying Section 2 after a dilation compares their costs within the square of that factor. Let $\delta$ tend to zero.

\subsection{The ball is a saddle point}
\textbf{Theorem 5.} Let $f$ be an even polynomial on the sphere and let $K_t$ have support $1+tf$. Write $g=T^{-1}f$, with the inverse taken on even polynomials. Then
\[ \frac{F(K_t)}{F(B)}=1+t^2\int(f^2+|\nabla f|^2/2-fg)\,d\sigma+O(|t|^3). \]
The gradient is spherical. Both signs of the quadratic coefficient occur in every dimension $n\ge2$, even for smooth strictly convex zonoids.

\textbf{Proof.} The maximizing unit vector in the formula for the gauge at $u$ moves by $-t\nabla f(u)+O(t^2)$. This follows by differentiating the tangential critical point equation in Section 5.2. Expanding the numerator and denominator gives
\[ p_{K_t}(u)=1-tf(u)+t^2P(u)+O(|t|^3),\qquad P=f^2+|\nabla f|^2/2. \]
Since the tangential gradient is the orthogonal projection of an ambient polynomial gradient onto the tangent space, $P$ is an even polynomial. Consider the densities
\[ D=1+tg,\qquad N=1-tg+t^2T^{-1}P-C|t|^3. \]
For sufficiently large fixed $C$ and small $|t|$ both densities are positive and $TD=h_{K_t}$, $TN\le p_{K_t}$. Thus $K_t$ is a zonoid. Expanding the two bounds of Section 5 and using preservation of the integral by $T$ gives the same quadratic term on both sides, proving the formula.

\textbf{Two explicit directions.} Take $f(u)=\mathrm{Re}((u_1+i u_2)^j)$ with $j=4$ or $6$. This is a nonzero spherical harmonic of degree $j$. By integration by parts $\int|\nabla f|^2\,d\sigma=j(j+n-2)\int f^2\,d\sigma$. The coefficient divided by $\int f^2\,d\sigma$ is therefore
\[ 1+2(n+2)+(n+1)(n+3)>0\qquad(j=4), \]
\[ 1+3(n+4)-(n+1)(n+3)(n+5)/3<0\qquad(j=6). \]
The support functions converge uniformly to one, and the indicated signs persist for all sufficiently small nonzero $t$. In particular the ball fails to be a local minimum even within the symmetric class. This disproves [1, Conjecture 1.6].

\section{The integrality gap}
An optimal fractional enclosure can distribute its cost continuously. We now ask how much extra cost is needed to replace it by finitely many ordinary vertices. Write
\[ S_n=\max_{K=-K} V(K)/F(K),\quad G_n=\max_{g(K)=0} V(K)/F(K),\quad b_n=V(B_2^n)/F(B_2^n). \]

\textbf{Theorem 6.} For $n\ge2$ one has
\[ b_n=\frac{n^{3/2}\Gamma(n/2)}{\sqrt{\pi}\,\Gamma((n+1)/2)}\le S_n\le G_n<19n,\qquad S_n\le\frac{3\sqrt{3}}{2}n. \]
In particular both maxima have linear growth since $b_n/n\to\sqrt{2/\pi}$. In fact $G_n>b_n$ for every $n\ge2$, and $S_n>b_n$ for $n=2,4$. We first prove the upper bounds and the ball formula. The strict comparisons follow in Section 7 and the subsequent analysis.

\textbf{Symmetric upper bound.} Let $m$ be the integer part of $3n/2$. Choose $x_i\in K$, $1\le i\le m$, maximizing the determinant of $A=\sum_i x_i x_i^T$. It is positive. For $x\in K$ write $q=x^TA^{-1}x$, $d_i=x_i^TA^{-1}x_i$, $b_i=x_i^TA^{-1}x$. Comparing with the determinant after replacement of $x_i$ by $x$ gives
\[ 1\ge(1-d_i)(1+q)+b_i^2. \]
Since $\sum_i d_i=n$ and $\sum_i b_i^2=q$, one gets $q\le n/(m-n+1)$. The identity $x=\sum_i b_i x_i$ implies $\sum_i|b_i|\le\sqrt{mn/(m-n+1)}$. For $K=-K$ the corresponding positive and negative multiples of the $x_i$ therefore give, using $F\ge L_n\ge2\sqrt{n}$,
\[ \frac{V(K)}{F}\le m\sqrt{\frac{m}{m-n+1}}\le\frac{3\sqrt{3}}{2}n. \]

The symmetric estimate $V(K)\le5.15935n^{3/2}$ in the companion manuscript [14] would sharpen this to $S_n\le5.15935n^{3/2}/L_n\le2.579675n$. The displayed theorem uses only the shorter determinant argument.

For centered bodies the difficulty is that the negative of a cheap vertex can be expensive. We use a selection lemma based on the volume method of Reis and Rothvoss [11] and Basu et al. [12]. Applying it to affine functionals will allow a single additional vertex to account for the lack of symmetry.

\subsection{Selecting a short list}
\textbf{Lemma 2.} Suppose $X$ has compact support in $\R^d$. For every $L>0$ one can choose $m\le(\sqrt{L}+\sqrt{d})^2$ points $x_j$ in its support, allowing repetitions, such that
\[ \sum_{j=1}^m|\langle x_j,y\rangle|\ge L\,\E|\langle X,y\rangle|\qquad(y\in\R^d). \]
It suffices to prove this for a finite support $u_1,\ldots,u_N$ spanning the space. Otherwise restrict to the span, or approximate by finite laws and pass to a subsequence with fixed list length and convergent entries. The zero law is immediate.

\textbf{Proof.} Put $\lambda_i=L\,\Pr(X=u_i)$. For $z\in\R^N$ let $H(z)$ be the $d$-dimensional volume of the set
\[ \{v:\langle v,y\rangle\le\sum_i z_i|\langle u_i,y\rangle|,\quad\forall y\in\R^d\}, \]
with empty volume zero. This function is nonnegative, homogeneous of degree $d$, nondecreasing in every coordinate and separately convex.

For the last assertion, take $u_i=r e_d$, $r>0$, by a rotation. On each line parallel to $e_d$, the inequalities with $y_d=0$ are independent of $z_i$. Those with $y_d=1$ give an upper endpoint $A+rz_i$ and those with $y_d=-1$ give a lower endpoint $B-rz_i$. Thus the fiber length is zero or $(A-B+2rz_i)_+$, with the latter rule on fibers satisfying the horizontal constraints and having finite endpoints. Integrate over the base. A zero generator has no effect. The body lies in a ball of radius $\sum_i |z_i||u_i|$, so the same argument gives local Lipschitz continuity and polynomial growth bounds for the derivatives.

Take independent Poisson variables $\eta_i$ of means $\lambda_i$ and set $z=\eta-\lambda$. First take generic positive means, so $H$ is differentiable at all lattice translates of $-\lambda$ by almost-everywhere differentiability. Put $H_i=H(z+e_i)$ and abbreviate $H=H(z)$. Convexity in one variable bounds the unit secant slope between the endpoint derivatives. Hence
\[ H_i\,\partial_i H(z+e_i)-H\,\partial_i H(z)\ge (H_i-H)^2. \]
Euler's identity and the Poisson shift formula $\E[\eta_i g(z)]=\lambda_i\E g(z+e_i)$ now give
\[ d\,\E H^2=\sum_i\E[z_i H\,\partial_i H(z)]\ge\sum_i\lambda_i\E(H_i-H)^2. \]

Apply the triangle inequality to $H_i=H+(H_i-H)$ in the weighted $L^2$ norm to get
\[ \E[(\sum_i\eta_i)H^2]=\sum_i\lambda_i\E H_i^2\le(\sqrt{L}+\sqrt{d})^2\E H^2. \]
The second moment is positive since all counts can exceed their means simultaneously and the generators span. Some realization with $H>0$ therefore has the asserted count bound. Adding the constraints at $y$ and $-y$ proves the lemma for the multiset with multiplicities $\eta_i$. For arbitrary positive means, approximate by generic ones and keep a constant subsequence of the bounded integer count vectors. This completes the proof of the lemma.

\subsection{Rounding for a centered body}
Apply Lemma 2 to $(X,1)$ for the optimal law of Section 2. Put $d=n+1$, $W=m/L$, $s=\sum_j x_j/L$ and $v=(\E X-s)/2$, where $x_j\in K$ are the first $n$ coordinates of the selected points. For $T=\langle X,y\rangle$ and $t_j=\langle x_j,y\rangle$,
\[ \E|T-b|\le\frac{1}{L}\sum_j|t_j-b|\qquad(b\in\R). \]
Thus $W\ge1$. Use $b=a=\max(0,\max_j t_j)$. Since $T_+\le a+(T-a)_+$,
\[ \E T_+\le\frac{a+\E T+\E|T-a|}{2}\le\frac{W+1}{2}a+\langle v,y\rangle. \]
Taking $b=-h_K(-y)$ gives $2\langle v,y\rangle\le(W-1)h_K(-y)$, so $v\in-(W-1)K/2$ and $p_K(v)\le n(W-1)/2$.

Write $A=(W+1)/2$ and $B=n(W-1)/2$. The support inequality places $K$ inside $F(A\,\mathrm{conv}\{0,x_1,\ldots,x_m\}+v)$. For $0<q<1$, the points $FAx_j/q$, $Fv/(1-q)$ and zero enclose this translate. Minimizing $mA/q+B/(1-q)$, with endpoint values understood by limits, yields
\[ \frac{V(K)}{F}\le(\sqrt{mA}+\sqrt{B})^2. \]
Take $L=25(n+1)/16$. Then $m\le81(n+1)/16$, $W\le81/25$ and
\[ \frac{V(K)}{nF}\le(\sqrt{\frac{81}{16}\frac{53}{25}(1+1/n)}+\sqrt{\frac{28}{25}})^2. \]
This is below $19$ for $n\ge70$ and tends to a value below $18.79$. Since $K$ has zero in its interior, zero is redundant in the list. Thus at most $81(n+1)/16+1$ points are needed.

\subsection{Small dimensions and the ball}
\textbf{Small dimensions.} Take a maximum-volume simplex with vertices $v_0,\ldots,v_n$ in $K$. The barycentric coordinates $a_i$ of any $x\in K$ satisfy $|a_i|\le1$, by replacing one simplex vertex. Since $x=\sum_i(1+a_i)v_i-\sum_i v_i$, the points $2(n+2)v_i$ and $-2\sum_i v_i$ enclose $K$. Their cost is at most $4(n+1)^2$. Since $F\ge m_{n-1}\ge2\sqrt{n-1}$, this gives $V(K)/(nF)\le2(n+1)^2/(n\sqrt{n-1})<19$ for $2\le n<70$. The expression decreases and then increases on this interval, so the endpoints suffice.

\textbf{The ordinary cost of the ball.} We include the proof from [13] because the equality case will be needed. Write $B=B_2^n$ and consider a polytope containing $B$ with vertices $v_i$. Triangulate the facets without new vertices. Sample one simplex with probability proportional to the volume of its cone from zero. Let $Y$ be its outer unit normal divided by its supporting distance and $J_i$ the indicators of its vertices. For a boundary simplex of area $a$ and distance $d$ the cone volume is $ad/n$, and the simplex centroid is the sum of its vertices divided by $n$. The divergence theorem applied to constant and linear functions therefore gives
\[ \E Y=0,\qquad \E[Y(\sum_i J_i v_i)^T]=I. \]

Put $C=\E YY^T$. The preceding identity makes $C$ positive definite, with trace at most one. Multiplying the identity by $C^{-1/2}$ and taking traces gives, by convexity and Cauchy-Schwarz,
\[ n^{3/2}\le\tr C^{-1/2}\le\sum_i |v_i|\sqrt{\mathrm{Var}(J_i)}\le\frac{1}{2}\sum_i|v_i|. \]
The regular cross-polytope with vertices $\pm\sqrt{n}e_i$ attains equality. This proves $V(B)=2n^{3/2}$, hence the formula for $b_n$. The asymptotic follows from Stirling's formula.

Equality forces $C=I/n$, every $\E J_i=1/2$ and $\sqrt{n}\langle v_i/|v_i|,Y\rangle=2J_i-1$. Thus there are $2n$ vertices, all of length $\sqrt{n}$. The negative of every vertex satisfies every facet inequality. The polytope is therefore symmetric, and substitution in the matrix identity gives $\sum_i v_i v_i^T=2nI$. Consequently the optimum is a regular cross-polytope up to rotation, as in [13].

\textbf{The planar interval.} Theorem 1 gives $F(K)\ge3$ for symmetric planar bodies, with equality at the affine-regular hexagon $H$. Using the values $V(H)=3+2\sqrt{2}$ and $\max_{K=-K}V(K)<6$ reported in [15] in dimension two would give
\[ 1+2\sqrt{2}/3\le S_2<2. \]
The preprint labels these results as provisional. Our strict comparison with the disc does not depend on them.

\section{Perturbing an optimal enclosure}
For the strict part of Theorem 6, the stationarity of $F$ makes any positive first variation of $V$ sufficient. The minimizing enclosure may rotate and may lose its symmetry under perturbation. We first derive a test that allows for both effects.

Take a support function $h_t=1+tf+O(t^2)$ on the sphere with $f$ a polynomial. For an orthogonal matrix $Q$ put $f_i=f(Qe_i)$, $a_Q=\sum_i(f_i+f(-Qe_i))/(2n)$. For signs $s$ put $w=s/\sqrt{n}$, $f_s=f(Qw)$. A probability law on $\{-1,1\}^n$ is admissible if $\E s=0$ and $\E ss^T=I$. Uniform signs are admissible. Define
\[ \gamma(f)=\min_Q(\max_{\mathrm{admissible}}\E f_s-a_Q). \]
If $\gamma(f)>0$ then for $t$ positive and small,
\[ V(K_t)/V(B)\ge 1+\gamma(f)t/2. \]
This test is from [14]. Since the maximum ranges over laws with zero mean, a linear summand in $f$ has no effect. Theorem 4 transfers every strict increase from this test to the ratio.

\textbf{Proof of the test.} Suppose the asserted bound fails along a sequence tending to zero. Optimal enclosing polytopes exist, because each actual vertex costs at least one, so both their number and their positions are bounded in a minimizing sequence. By compactness and Section 6.3, the polytopes converge along a subsequence to a regular cross-polytope. Indeed, their limiting costs equal the ball optimum and no redundant point can remain, since each limiting point has norm at least one. The same reasoning applies to any sequence with cost ratio at most $1+O(t)$.

Label the vertices in pairs according to their opposite limits. The polar decomposition of the matrix of half-differences gives the following expression for the vertices
\[ \sqrt{n}\,Q(\pm(I+A)e_i+Be_i),\qquad A=A^T,\qquad r^2=\|A\|_F^2+\|B\|_F^2\to0. \]
Here $B$ in matrix expressions denotes the scaled midpoint matrix in the rotated frame, and $\|\cdot\|_F$ is the Frobenius norm. The frame $Q$ may vary. For each $s$ select the vertex of sign $s_i$ from pair $i$. For $C_s=A+B\,\mathrm{diag}(s)$ the polar point $Q(I+C_s)^{-T}w$ has scalar product one with each selected vertex and strictly less with all others by continuity. Containment and the axis tests for the gauge give, writing $R_t=V(K_t)/V(B_2^n)$,
\[ h_t(Q(I+C_s)^{-T}w)\le1,\qquad R_t\ge\frac{1}{2n}\sum_{i,\epsilon=\pm1}\frac{1+A_{ii}+\epsilon B_{ii}}{h_t(\epsilon Qe_i)}. \]
Here $h_t$ is extended homogeneously. Expanding the inverse around $I$ and using the smoothness of $f$ gives the first-order constraints
\[ w^T C_s w\ge t f_s-O(r^2+t r+t^2),\qquad R_t\ge1+\tr A/n-ta_Q-O(t r+t^2). \]

If $r/t$ is bounded, averaging the first-order constraints under a maximizing law gives $R_t\ge1+t\gamma(f)-O(t^2)$, since $\E w^T C_s w=\tr A/n$. Otherwise pass to a subsequence with $r/t\to\infty$ and $(A,B)/r\to(D,E)$. Then $s^TDs+s^TE\mathbf{1}\ge0$ for every sign vector and $\tr D\le0$ by the cost bound. Uniform averaging forces equality for each sign, so $D$ is diagonal and $E\mathbf{1}=0$.

For $J_s=D+E\,\mathrm{diag}(s)$ the quadratic term of the polar norm, after division by $r^2$, tends to
\[ |J_s^T w|^2/2+w^T J_s^2 w-(w^T J_s w)^2/2. \]
Under any admissible law its average is $(3\|D\|_F^2+\|E\|_F^2)/(2n)>0$, since $J_s w=Dw$, $D$ is diagonal and the cross terms have zero mean. Errors of size $O(t r+t^2)$ are $o(r^2)$. Hence averaging and using the cost bound gives $R_t\ge 1+t\gamma(f)+c r^2+o(r^2)$ for some $c>0$, a contradiction. This proves the test.

\subsection{Centered examples from cubic perturbations}
We apply the test in dimension three and all dimensions at least five, using the examples from [14]. Put
\[ f(u)=u_1^3+\eta g(u),\qquad g(u)=-u_1^4\quad(n\ge5),\qquad g(u)=\frac{13}{10}u_1^4-u_1^6\quad(n=3). \]
We claim that $\gamma(f)>0$ for a small fixed $\eta>0$. Write $x=Q^Te_1$ and let $D_Q g$ be the uniform sign average of $g(Qw)$ minus its average over the frame axes.

The densities $1\pm s_i s_j s_k$ relative to uniform signs, for distinct $i,j,k$, are admissible and leave all even means unchanged. The larger of the two cubic means is $6|x_i x_j x_k|/n^{3/2}$. All such products vanish exactly on the compact set of frames for which $x$ has at most two nonzero entries. There it suffices to check that $D_Qg$ is strictly positive. By continuity this persists on a neighborhood, and on its complement the largest absolute triple product has a positive minimum, proving the claim for small $\eta$.

For $n\ge5$ the fourth moment of the signed sum gives, on the specified set,
\[ D_Q g=\frac{(n+2)\sum_i x_i^4-3}{n^2}\ge\frac{n-4}{2n^2}>0. \]
For $n=3$ write $x=(a,b,0)$ up to permutation and $p=a^2b^2$. Expanding the two moments gives
\[ D_Qg=\frac{13}{10}\frac{10p-2}{9}-\frac{39p-8}{27}=\frac{1}{135}. \]
Finally, $1+tf$ is the support function of a smooth strictly convex body for small $t$, since its spherical Hessian plus its value times the identity is positive definite. Its centroid is $tv+O(t^2)$ for a fixed $v$ by polar integration using the gauge expansion. Translating to the centroid adds only a linear term at first order. Theorem 4 and Section 7 now prove the assertion.

\subsection{Symmetric examples in dimensions two and four}
For the remaining cases of Theorem 6 take $h_t=1+tf$ with a spherical harmonic of degree six. In dimension two take $f(\cos\alpha,\sin\alpha)=\cos(6\alpha)$. In dimension four take
\[ f(x)=64x_1^6-80x_1^4+24x_1^2-1. \]
The latter is the degree-six zonal harmonic $U_6(x_1)$ on the unit three-sphere. Indeed, for $x_1=\cos\theta$ it is $\sin(7\theta)/\sin\theta$, and the marginal density of $\theta$ is $2\sin^2\theta/\pi$. In particular $\int f^2\,d\sigma$ equals $1/2$ in the plane and one in dimension four. By the spherical Laplacian,
\[ \int|\nabla f|^2\,d\sigma=6(n+4)\int f^2\,d\sigma. \]
Write $k_n$ for the reciprocal of the cosine multiplier in Section 5, so $k_2=35$ and $k_4=105$. The density $1+tk_n f$ with respect to $\sigma$ gives equality in the feasibility constraint of Section 5 and is positive for small $t$.

By Theorem 5 we know the exact relative change through second order,
\[ \frac{F(K_t)}{F(B_2^n)}=1+t^2(1+3(n+4)-k_n)\int f^2\,d\sigma+O(|t|^3). \]
The quadratic coefficients are $-8$ in dimension two and $-80$ in dimension four. We will prove
\[ \frac{V(K_t)}{F(K_t)}\ge b_n(1+c_nt^2+o(t^2)),\qquad c_2=4/5,\quad c_4=10. \]
Thus a first-order increase in the ordinary cost is unnecessary. It suffices to show that any decrease in that cost is smaller than the fractional decrease.

\textbf{Why the first-order terms cancel.} For the ordinary index use the notation of Section 7. All averages over signs from here on are uniform. We have $\E f_s=a_Q$ for every $Q$. In the plane each pair of orthogonal directions has opposite values of $f$, which proves this both for the axes and for the diagonals. In dimension four, writing $x=Q^Te_1$, $T=\sum_i x_i^4$ and $U=\sum_i x_i^6$, both averages equal $16U-20T+5$. This follows from
\[ \E\langle x,s\rangle^4=3-2T,\qquad \E\langle x,s\rangle^6=15-30T+16U. \]
This identity is needed for every frame, since the minimizing enclosure can rotate as $t$ varies.

\subsection{A lower bound for the ordinary index}
Set $L=\liminf_{t\downarrow0}(R_t-1)/t^2$. Consider a sequence realizing the lower limit, assuming $R_t\le1+O(t^2)$ since otherwise the assertion follows. By Sections 7 and 7.1, $r=O(t)$, as the unbounded case would give a strictly positive quadratic term in $r$ after uniform averaging. Pass to limits $(A,B)/t\to(D,E)$ and $Q\to Q_0$. In second-order coefficients evaluate all frame quantities at $Q_0$, retaining the varying frame in first-order terms.

The limiting facet inequalities are equalities, since their mean is tight by the cost test. Comparing opposite signs yields $E\mathbf{1}=0$ and $w^TDw=f_s$. Put $\theta_s=Dw-f_sw$ and $g_s=Q_0^T\nabla f(Q_0w)$. Expansion of the facet inequalities gives
\[ \tr A/n-ta_Q\ge t^2(\frac{3}{2}\E|\theta_s|^2+\frac{\|E\|_F^2}{2n}-\E\langle g_s,\theta_s\rangle)+o(t^2). \]
Indeed, the norm contributes the quadratic expression of Section 7. Multiplying it by the support factor adds $-f_s^2-\langle g_s,J_s^T w\rangle$. In fact $J_s w=Dw$, and $J_s^T w-Dw=\mathrm{diag}(s)E^Tw$ is even under $s\mapsto-s$. Both $Dw$ and $g_s$ are odd. Thus the cross terms involving $E$ vanish in the average and $\E|J_s^T w-Dw|^2=\|E\|_F^2/n$. The other terms reduce using $|Dw|^2-f_s^2=|\theta_s|^2$ and $\langle g_s,w\rangle=0$. Since $f$ is even, the two terms involving $B_{ii}$ in the axis test cancel. Its second-order coefficient is
\[ \frac{1}{n}\sum_i(f_i^2-f_iD_{ii})=a^2-\E\langle (H-a_{Q_0}I)w,\theta_s\rangle, \]
where $H=\mathrm{diag}(f_i)$ and $a^2=\sum_i(f_i-a_{Q_0})^2/n$. This follows by expanding $Dw=f_sw+\theta_s$ and using $w_i^2=1/n$.

Let $b^2=\E|\theta_s|^2$ and $G^2=\E|g_s|^2$. Cauchy-Schwarz now bounds the lower limit by
\[ \liminf_{t\downarrow0}\frac{R_t-1}{t^2}\ge a^2+\frac{3}{2}b^2-(G+a)b\ge -G^2/5. \]
Indeed, $a^2-ab\ge-b^2/4$, leaving $5b^2/4-Gb\ge-G^2/5$. In the plane $G^2\le36$ by direct differentiation. Thus the gain in the ratio is at least $8-36/5=4/5$ at second order. In dimension four it remains to bound $G^2$.

\subsection{The four-dimensional estimate}
For $v=x_1^2$ the squared spherical gradient equals $v(1-v)(384v^2-320v+48)^2$. The polynomial
\[ P(v)=260+360v-v(1-v)(384v^2-320v+48)^2 \]
is positive on $[0,1]$. To check this with integers, for each $j=0,1,2,3$ expand $15P((j+x)/4)$ in the degree-six Bernstein basis on $[0,1]$. The coefficient rows, in increasing order of $j$, are
\[ (3900,2685,3534,4455,4960,5105,5070), \]
\[ (5070,5035,4820,4605,4694,5095,5640), \]
\[ (5640,6185,6874,7539,7836,7365,6330), \]
\[ (6330,5295,3696,1737,226,1235,9300). \]
All entries are positive. Since $\E (Q_0w)_1^2=1/4$, the asserted estimate is $G^2\le260+360/4=350$. Together with the fractional estimate this gives the relative gain $80-70=10$ claimed in Section 7.2. This completes Theorem 6.

\textbf{Further symmetric comparisons.} The first-order test in [14] supplies even continuous functions with $\gamma(f)>0$ in dimensions at least five, with finite checks in some dimensions. A uniform approximation by an even polynomial preserves positivity, since $\gamma$ changes by at most twice the uniform error. Subject to the results of [14], Theorem 4 and Section 7 then give $S_n>b_n$ in those dimensions as well. We do not use the finite checks in any theorem here.

\section{Questions}
\textbf{The first unknown symmetric minimum.} Is the eleven-line example optimal in dimension four? The interval in Section 1.1 has length less than $0.047$. The matrix formulation of Section 4.3 gives a route to a lower bound without prescribing the support of an optimizing law.

\textbf{The effect of centering.} Do $a_n=m_n$ and $A_n=2n$ hold for every $n$? Section 3.1 reduces both questions to the symmetric problem in the presence of a compact group with no common nonzero fixed vector. The centroid condition alone does not supply the averaging argument.

\textbf{The integrality gap.} Is the ball asymptotically extremal for the ratio in the symmetric class? In particular, does $S_n/n$ tend to $\sqrt{2/\pi}$? The strict perturbative comparisons give no fixed improvement in that coefficient. Even in dimension three the comparison of $S_3$ with $b_3$ remains unresolved here.

\clearpage
\section*{References}
\small

[1] H. Huang and B. A. Slomka. Approximations of convex bodies by measure-generated sets. \arx{1706.07112}. Conjecture numbering follows the preprint.

[2] B. Bukh and C. Cox. Nearly orthogonal vectors and small antipodal spherical codes. \arx{1803.02949}.

[3] T. Kobos. Spaces with the maximal projection constant revisited. \arx{2505.24526}.

[4] B. Der\k{e}gowska and B. Lewandowska. Maximal projection constants and extremal vector configurations. Some conjectures and examples. \arx{2608.08695}.

[5] B. Der\k{e}gowska, M. Fickus, S. Foucart and B. Lewandowska. On the value of the fifth maximal projection constant. \arx{2206.01596}.

[6] K. Bezdek and A. E. Litvak. On the vertex index of convex bodies. Advances in Mathematics 215 (2007), 626-641.

[7] D. J. H. Garling and Y. Gordon. Relations between some constants associated with finite dimensional Banach spaces. Israel Journal of Mathematics 9 (1971), 346-361.

[8] A. Pietsch. History of Banach Spaces and Linear Operators. Birkhäuser, Boston, 2007. Sections 6.3.19.4 to 6.3.19.6.

[9] J. P. Deschaseaux. Une caractérisation de certains espaces vectoriels normés de dimension finie par leur constante de Macphail. C. R. Acad. Sci. Paris Sér. A-B 276 (1973), A1349-A1351.

[10] D. J. H. Garling. Operators with large trace, and a characterization of $\ell_\infty^n$. Mathematical Proceedings of the Cambridge Philosophical Society 76 (1974), 413-414.

[11] V. Reis and T. Rothvoss. Linear-size $\ell_1$ sparsifiers. \arx{2606.28147}.

[12] A. Basu, J. Brakensiek, Y. Chen, A. Putterman, V. Reis and Z. Zhang. Optimal sparsifiers for Minkowski sums and sums of seminorms. ECCC TR26-132 (2026).

[13] A. Schejter. The vertex index of the Euclidean ball. Manuscript, 2026.

[14] A. Schejter. Bounds for the vertex index of convex bodies. Companion manuscript, December 2026.

[15] R. Barritz. The vertex index of the affine-regular hexagon. Hexagon 2612.02672v1 (2026), preprint.

[16] C. Franchetti and G. F. Votruba. Perimeter, Macphail number and projection constant in Minkowski planes. Boll. Un. Mat. Ital. B (5) 13 (1976), 560-573.

\end{document}